\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,xcolor}
\usepackage[expansion=false]{microtype}
\usepackage[width=152mm,height=235mm,headheight=14pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\definecolor{marine}{RGB}{26,71,102}
\hypersetup{colorlinks=true,allcolors=marine,pdftitle={CGI 86 — Two Holomorphic Coordinates Separate Every Infinite Tower of Compatible Complex Roots},pdfauthor={Rui Hao}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\D}{\mathcal D}
\newcommand{\T}{\mathcal T}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\ii}{\mathrm i}
\newcommand{\e}{\mathrm e}
\newcommand{\im}{\operatorname{Im}}
\numberwithin{equation}{section}
\title[Two holomorphic coordinates for towers of roots]{CGI 86 --- Two Holomorphic Coordinates Separate\\
Every Infinite Tower of Compatible Complex Roots}
\author{Rui Hao}\date{}
\begin{document}
\begin{abstract}
On every infinite tower of compatible roots over the punctured
complex plane, exactly two complex coordinates are needed to separate
the states in each fibre by a continuous leafwise holomorphic map.
Two explicit series in the roots and their reciprocals separate
states differing at level $j$ by at least $(2-\sqrt{2})/n_j$,
uniformly in the base point, where $n_j$ is the root order.
The obstruction to a single coordinate follows from Picard's theorem.
On a fixed compact annulus, we also determine the cost of prescribing
arbitrary nonincreasing positive gaps $\delta_j$. For successive
degree ratios bounded by a polynomial in $j$, the least radius in
$\mathbb C^q$ is comparable to $\sum_j n_j^{1/(2q)}\delta_j$.
The lower bound holds on one fibre without regularity assumptions.
For the upper bound we schedule the carries of a mixed radix expansion
and smooth the periodic motions separately.
\end{abstract}
\maketitle
\begin{center}
\small This is the eighty-sixth paper in the series \emph{Complex Geometry of Integers}.
\end{center}

\section{Separation over a known base point}

\subsection*{A hundred steps and an infinite tower}
Take successive square roots of a point $R$ with $1/2\le |R|\le2$.
At step $j$ there are $2^j$ possible roots. Require a gap of at least
$2^{-j/2}$ between readings of any two states that differ at that step
over the same $R$. With $q$ complex coordinates, the sum controlling
the minimum radius through level $J$ is
\[
 A_q(J)=\sum_{j=1}^J 2^{j/(2q)}2^{-j/2}.
\]
One coordinate gives $A_1(100)=100$.
Two coordinates give $A_2(100)\approx5.28521335$ and
\[
 A_2(\infty)=\sum_{j\ge1}2^{-j/4}
            =\frac{1}{2^{1/4}-1}\approx5.28521351.
\]
Theorem~\ref{th:ann} compares these sums with the optimal radii
up to constant factors. On the whole punctured plane the number
two has a different significance. Even if we drop all prescribed
gaps and allow unbounded readings, one coordinate cannot distinguish
all states in every fibre. Two explicit coordinates suffice.

\subsection*{The tower}
Fix a strictly increasing chain of integers
$1=n_0\mid n_1\mid n_2\mid\cdots$, and set $k_j=n_j/n_{j-1}$.
The space $\T$ consists of tuples
\[
      (R,w_1,w_2,\ldots),\qquad R\in\C^\times,\quad
      w_j^{k_j}=w_{j-1},\quad w_0=R ,
\]
with the product topology. We use the parametrization
\[
 \D=\varprojlim \Z/n_j\Z,\quad R=\e^{2\pi\ii z},\qquad
 w_j=\exp(2\pi\ii(z+x_j)/n_j),\qquad z\in\C,\quad x\in\D .
\]
Thus a continuous map to $\C^q$ is represented by a continuous
function $F$ with $F(z+1,x)=F(z,x+1)$. We call it leafwise
holomorphic when $F(\cdot,x)$ is entire for every $x$.

\begin{theorem}[Global separation]\label{th:global}
For every infinite chain, two complex coordinates are necessary
and sufficient for a continuous leafwise holomorphic map to be
injective on each fibre over $\C^\times$. In fact, put
\begin{equation}\label{eq:pair}
 F(w)=(F_+(w),F_-(w)),\qquad
 F_\pm(w)=\sum_{j\ge1}\frac{w_j^{\pm1}}{n_{j-1}} .
\end{equation}
For states $w,v$ over the same base point,
\begin{equation}\label{eq:globalgap}
 w_j\ne v_j\quad\Longrightarrow\quad
 \|F(w)-F(v)\|_\infty\ge\frac{2-\sqrt2}{n_j}.
\end{equation}
If a scalar separates all distinct residues at a fixed level $j$
with $n_j\ge3$ on the whole base, it has the form
\begin{equation}\label{eq:aff}
          H(R)+J(R) w_l^h,\qquad n_j\mid n_l/\gcd(n_l,h),
\end{equation}
where $h$ is an integer, $H,J$ are holomorphic on $\C^\times$
and $J$ has no zeros. Conversely every such scalar separates that level.
\end{theorem}

The lower bound in \eqref{eq:globalgap} is uniform in $R$ and decreases
with depth. It also holds in the Euclidean norm. Prescribing the gaps
in advance on a compact annulus leads to a second problem.

Let $T>0$. On the closed annulus
$\e^{-2\pi T}\le |R|\le \e^{2\pi T}$, prescribe nonincreasing
numbers $\delta_j>0$. We require
\begin{equation}\label{eq:sep}
  \|F(z,x)-F(z,y)\|_2\ge\delta_j
   \quad\text{if }|\im z|\le T,\quad x_j\ne y_j .
\end{equation}
The base point is the same in the two inputs. The radius of $F$
is its supremum norm on this part of the tower.

\begin{theorem}[Prescribed gaps on an annulus]\label{th:ann}
Suppose $2\le k_j\le(j+1)^C$ for some $C\ge1$.
Put $D=2q$ and
\[
                           A=\sum_{j\ge1} n_j^{1/D}\delta_j .
\]
The infimum of the radii of leafwise holomorphic maps satisfying
\eqref{eq:sep} lies between $c_D A$ and $C_{D,C,T}A$, with positive
constants independent of the tower and gaps. The lower bound
holds for arbitrary maps on any one fibre, without the growth
hypothesis. If $A<\infty$, the upper bound is achieved up to the
stated factor by a locally uniform sum of functions of single roots.
\end{theorem}

In particular, a scalar suffices on any preassigned compact annulus
for $\delta_j=j^{-2}/\sqrt{n_j}$. The scalar may depend on the annulus.

\subsection*{Relation to earlier work}
In this series, \cite{CGI28} recovers root multipliers from joint
winding data. The covering obstruction in \cite{CGI32} concerns
simultaneous roots of a countable family of functions.
For a compatible tower over the circle, \cite[Corollary~6.2]{CGI81}
estimates the radius of a single moving complex coordinate and
bounds its speed. Here the input includes the compatible root state.
We require holomorphic dependence on the leaf parameter and distinguish
global separation from prescribed gaps on a chosen annulus.

The geometric setting is related to embeddings of solenoids
\cite{CF,Ch} and to holomorphic almost periodic functions on
coverings \cite{BrK}. The base coordinate is retained throughout.
For instance, a separating pair on all fibres gives an embedding
into $\C^\times\times\C^2$ by adjoining $R$, by compactness over
each compact subannulus. We require no extension to a neighbourhood
in an ambient Euclidean space.

The volume argument for ultrametric embeddings in \cite{BCIS}
gives the necessary sum in Theorem~\ref{th:ann}. The problem in
the other direction is to realize that sum while continuing around
the annulus holomorphically. A uniform approximation of the entire
configuration by a small absolute error would lose the fine gaps.
We use long periods to make each motion slow, leave space for
one moving configuration inside the preceding stationary one, and
arrange exact cancellation of all earlier approximation errors
when comparing two states.

\section{Global separation and the case of two residues}

\begin{proof}[Proof of Theorem~\ref{th:global}]
For a scalar separating the stated level put
$f(z)=F(z,0)$ and $g(z)=f(z+1)-f(z)$. Both $g(z)$ and
$g(z)+g(z+1)$ are nowhere zero since the residues of $0,1,2$
are distinct. Thus $g(z+1)/g(z)$ omits $0,-1$ and is a constant
$\lambda$ by Picard's theorem.

For fixed $z$ the values $f(z+k)$, $k\in\Z$, lie in the compact
set $F(z,\D)$. Thus $\lambda\ne1$ and $|\lambda|=1$. Set
$b=g/(\lambda-1)$. Then $f-b$ is one-periodic, say $H(R)$, and
\[
                    F(z,k)=H(R)+b(z)\lambda^k .
\]
By continuity and density of the integers in $\D$, the function
$k\mapsto\lambda^k$ extends to a continuous circle character of $\D$.
The inverse image of a sufficiently small arc about one contains
the kernel of some level projection. As that arc contains no
nontrivial subgroup, the character factors through level $l$.
Hence $\lambda=\exp(2\pi\ii h/n_l)$. Now $b(z)\exp(-2\pi\ii hz/n_l)$
descends to a nowhere zero function $J(R)$. This gives
\eqref{eq:aff}. The character identifies two integer labels precisely
when their difference is divisible by its order. The divisibility
condition follows and also proves sufficiency for all labels.
No scalar of this form separates an infinite fibre.

For sufficiency, both series in \eqref{eq:pair} converge uniformly
over each compact base annulus. Indeed, the root moduli and their
reciprocals are uniformly bounded there and $n_{j-1}\ge 2^{j-1}$.
Each summand respects the identification $(z+1,x)\sim(z,x+1)$
and is entire in $z$. The pair is continuous and leafwise holomorphic.

Suppose $w_j\ne v_j$ over the same $R$, and let $i\le j$ be the
first index of disagreement. To estimate the distance, use $F_+$
when $|R|\ge1$ and $F_-$ when $|R|<1$. Both coordinates are defined
on the entire tower. In the chosen coordinate the powers of the two
roots at level $h$ have common modulus
\[
 \rho_h=\exp\bigl(\lvert\log |R|\rvert/n_h\bigr),\qquad
 1\le\rho_h\le\rho_i\quad(h\ge i).
\]
Measure differences in units of $\rho_i/n_i$. At the first split
the quotient of the roots is a nontrivial $k_i$th root of unity.
The leading difference therefore has size at least
$2k_i\sin(\pi/k_i)$, while the sum of the absolute values of all
later differences is at most
\[
 2\sum_{h>i}\frac{n_i}{n_{h-1}}\le 4 .
\]
For $k_i\ge3$ this leaves at least $3\sqrt3-4$, since
$x\sin(\pi/x)$ is increasing for $x\ge2$ by
$\sin t-t\cos t>0$ for $0<t\le\pi/2$.

If $k_i=2$, the leading difference has size $4$.
For $k_{i+1}\ge3$ the tail is bounded by $2(1+2/3)=10/3$.
When $k_{i+1}=2$, the quotient at level $i$ is $-1$ and at level
$i+1$ it is $\pm\ii$. The next difference costs at most $\sqrt2$
and the remaining tail costs at most $2$. In every case the distance
in the chosen coordinate is at least
\[
 (2-\sqrt2)\frac{\rho_i}{n_i}\ge\frac{2-\sqrt2}{n_j}.
\]
This proves \eqref{eq:globalgap}.
\end{proof}

\begin{proposition}\label{prop:two}
For $n_j=2$ the scalars separating the two residues are those
in \eqref{eq:aff} and the following additional family, available
only if $4\mid n_l$ at some level. Choose a nowhere zero entire
function $g$ with $g(z+2)=-g(z)$ and $g(z+1)/g(z)$ nonconstant.
Put
\[
 f(z)=H(\e^{2\pi\ii z})-\tfrac12(g(z)+g(z+1)),\qquad F(z,x)=f(z+k),
\]
where $H$ is holomorphic on $\C^\times$ and $k$ represents $x$ modulo
four.
\end{proposition}
\begin{proof}
Keep $f,g$ from the preceding proof. Both $g(z)$ and
$f(z+3)-f(z)=g(z)+g(z+1)+g(z+2)$ are nowhere zero. In a vanishing
sum of nowhere zero entire functions, terms grouped by constant
ratios sum to zero within each group. Indeed, if the nonzero
group sums gave a relation, dividing by the negative of one of
them would contradict Borel's lemma \cite[Theorem~13.1]{Vojta}.
Each nonzero group sum is still nowhere zero.

If $g(z+1)/g(z)$ is constant the preceding calculation applies.
Otherwise consecutive terms among the three translates cannot
be grouped. In the four-term relation the only possible pairing
forces $g(z+2)=-g(z)$. Then $f(z+4)=f(z)$. Some $n_l$ must be
divisible by four. Otherwise $n_l\equiv2\bmod4$ for all large $l$,
and $n_l\to0$ in $\D$ would imply $f(z+2)=f(z)$ and a constant
ratio $-1$. The displayed formula now follows since
$f(z)+(g(z)+g(z+1))/2$ is one-periodic. Conversely the four
differences between even and odd residues are, up to signs,
$g(z)$ and $g(z+1)$. For an example take
$g(z)=\exp(\pi\ii z/2+\exp(\pi\ii z))$.
\end{proof}

\section{The necessary sum and a choice of levels}

\subsection*{One fibre}
At a fixed base point choose one image point for each residue at
level $m$. In each level-$j$ class take the open $\delta_j/3$-neighbourhood
of its chosen points in $\R^D$. Let $b_j$ be the minimum over
these classes of the radius of a ball of equal volume. By disjointness
of the child neighbourhoods and the Brunn--Minkowski inequality,
\[
 b_m=\delta_m/3,\qquad
 b_j\ge k_{j+1}^{1/D}b_{j+1}+(\delta_j-\delta_{j+1})/3 .
\]
Indeed, enlarging the union by a ball of the indicated difference
of radii gives the parent neighbourhood. If the radius of the map
is $L$, then $L+\delta_1/3\ge n_1^{1/D}b_1$. Iterating gives
\[
 L\ge \frac13\sum_{j=1}^m(n_j^{1/D}-n_{j-1}^{1/D})\delta_j
 \ge\frac{1-2^{-1/D}}3\sum_{j=1}^m n_j^{1/D}\delta_j.
\]
This proves the lower bound.

\subsection*{Reserving room for approximation}
Assume $A<\infty$. We identify $\C^q$ with $\R^D$, using the
maximum norm for the geometry of cubes. We allow constants depending
on $D,C,T$. Set
\[
 d_j=\delta_j+\frac{A}{j^3 n_j^{1/D}},\qquad a_j=n_j^{1/D}d_j .
\]
Then $d_j$ is nonincreasing and $\sum a_j\le3A$. We group levels
into blocks. At the end of each block we will need a large branching
number, even for the binary tower. The following selection controls
the cost of merging a short terminal segment into a single step.

For each sufficiently large integer $i$, in the first half of
$[i^8,i^8+i^6]$ choose $l$ minimizing $a_l$. Then $a_l\le6A/i^6$.
Starting at $l$, stop at the first $r_i$ with
$\prod_{j=l}^{r_i}k_j\ge i^{2D}$. This takes $O_D(\log i)$ steps
and stays in the window. If $k_{r_i}\ge i^{2D}$, retain all
steps and use that last step as the terminal one. Otherwise replace
$[l,r_i]$ by a single terminal step with gap $d_l$. Its branching
number $K$ satisfies $i^{2D}\le K<i^{4D}$ and its normalized cost
is
\[
             n_{r_i}^{1/D} d_l=(K/k_l)^{1/D}a_l\le6A/i^2 .
\]
Every other step retains its original gap. The windows are disjoint.
A merged gap dominates all the gaps it replaces.

Let $N_i=n_{r_i}$ and $Q_i=N_i/N_{i-1}$. Block $i$ goes from
$r_{i-1}$ to $r_i$, with $Q_i$ terminal labels. In particular
\begin{equation}\label{eq:growth}
 \log Q_i=O_C(i^7\log i),\qquad
 \log N_{i-2}\ge (i-2)^8\log 2 .
\end{equation}
We will start with a sufficiently late block $I$. All earlier
levels will be handled by one finite root.

\subsection*{The size recursion}
Put $\alpha=2^{-1/D}$ and $B=\lceil2000/(1-\alpha)\rceil$.
For a retained step from level $v$ to level $w$ write $K=n_w/n_v$
and let $d$ be its gap. Define nonnegative sizes by
\begin{equation}\label{eq:rec}
 S_v=K^{1/D}(S_w+d)
 \begin{cases}
 1+4B/K^{1/D}, &\text{at the end of a block},\\
 1, &\text{otherwise}.
 \end{cases}
\end{equation}
Use the minimal solution obtained by truncation with final value
zero and monotone passage to the limit. Multiplying by $n_v^{1/D}$
in \eqref{eq:rec}, the total additive costs before the extra factors
are bounded by $3A+\sum_i 6A/i^2$. The product of the extra factors
is bounded by $\prod_i(1+4B/i^2)<\infty$. Thus
\begin{equation}\label{eq:sizes}
              S_v\le C_D A n_v^{-1/D},\qquad S_w\le\alpha S_v .
\end{equation}
All these bounds are uniform in the choice of the large initial
index $I$.

\section{Moving a finite block of labels}\label{sec:move}

Use the mixed radix digits of a residue, from least significant
to most significant. A prefix in block $i$ means agreement modulo
the corresponding partial product of the branching numbers of that
block. The permutation $b\mapsto b+1\bmod Q_i$ preserves these
prefix relations.

\begin{lemma}\label{le:move}
Write $S=S_{r_{i-1}}$, $s=S_{r_i}$. There are centres
$c_b\in\R^D$ indexed by $b\bmod Q_i$ with these properties.
\begin{enumerate}
\item The closed cubes of radii $4s$ at the centres, with the cube
at $b=0$ enlarged to radius $4Bs$, lie in the cube of radius $4S$
about zero. Two cubes with labels first differing at a retained
step are separated by at least the gap of that step.
\item With all terminal radii set to $4s$, the centres move from
$c_{b-1}$ to $c_b$ in unit time, maintaining those separations.
The moving cubes lie in the cube of radius $4BS$. Each centre
has Lipschitz constant at most $C_D Q_i^2 S$.
\end{enumerate}
Here radius and separation use the maximum norm.
\end{lemma}
\begin{proof}
At a level $v$ use an axis-parallel box of volume $(8S_v)^D$
and longest to shortest side ratio at most three. Start with a
cube. For a nonterminal step in \eqref{eq:rec}, put $h=S_w+d$.
Cut into $K$ equal-volume boxes of the same ratio bound. Indeed
for a quota $k>1$ cut along a longest side in the proportions
$\lfloor k/2\rfloor:\lceil k/2\rceil$ and repeat with those two
quotas. Each new length is at least one third of the former longest
side, so the ratio bound persists. Each box has volume $(8h)^D$.
Shrink about its centre by the factor $S_w/h$. Each face recedes
by at least $4d/3$. The child boxes have the required volumes and
the sibling gap is at least $d$.

At the terminal step fit a grid of pitch $8h$ into the parent.
The normalized side lengths $x_\nu$ have geometric mean
$L=K^{1/D}+4B$ and minimum at least $L/3$. Thus all
$\lfloor x_\nu\rfloor\ge B$ and
\[
 \prod_\nu\lfloor x_\nu\rfloor
   \ge (1-3/L)^D L^D=(L-3)^D\ge K+B^D-1 .
\]
In the parent of label zero use a contiguous $B$ by $\cdots$ by $B$
array for that label. Use single cells elsewhere. Centre the terminal
cubes in their allocations. Every face recedes by at least $4d$ from
the corresponding cell or array boundary. This proves the first part.

\subsection*{The motion}
Use ordinary terminal cubes throughout the motion. We describe
a recursion between any two such static configurations of a node
at level $v$, both centred at the origin, with any matching of
terminal labels preserving prefixes. This allows the aspect ratios
of the source and destination boxes to differ. The whole recursion
at this node stays within radius $4BS_v$. At a terminal leaf there
is no motion.

Translate the source configuration to
$-(4B-1500)S_v e_1$. Expand the offsets of its child centres about
this point by a factor increasing from one to $100$. Each child
configuration moves by translation. The old separating coordinate
for each pair only improves. Prepare the target positions by the
same prescription at $(4B-1500)S_v e_1$, initially empty.
The unexpanded offsets have norm at most $12S_v$, by the aspect
ratio bound. Within each group of expanded positions the centres
are at least $100(8h/3)$ apart, from the pre-shrink box widths or
the terminal grid pitch. Each child configuration fits in radius
$12S_w$ about its own centre.

Move one child at a time to the origin. Avoid the open cubes of
radius $40h$ around the other occupied centres, both on the source
and destination sides. These obstacles have disjoint closures,
and lie inside radius $(4B-260)S_v$ since $h\le S_v$. The endpoints
are outside them. Replace the parts of the straight path inside the
obstacles by paths along their boundaries. This is possible for
$D\ge2$ and each detour has length $O_D(h)$, by following faces.
Along the path the moving child's separation from the other children
is at least $40h-24S_w\ge d$.

At the origin recursively change that child to its target configuration,
then move it to its assigned position by the same detour rule. The
recursive region has radius at most $4B\alpha S_v$. All stationary
children have first coordinate of absolute value at least
$(4B-2712)S_v$ throughout their configurations. Since
$4B(1-\alpha)\ge8000$, the required separation holds during the
recursion too. When all children are in place, reverse the expansion
and translation on the destination side.

There are fewer than $2Q_i$ nodes, as every internal node has at
least two children. Each edge contributes two transfers with at
most $Q_i$ obstacles each. Their total length, including the
simultaneous translations and expansions counted by the maximum
distance moved in each, is $O_D(Q_i^2 S)$. Give each successive
motion time proportional to this length, omitting zero motions.
This proves the second part for the indicated prefix permutation.
\end{proof}

\section{Scheduling and holomorphic approximation}

For real $t$ let
\[
  b_i(t)=\lfloor t/N_{i-1}\rfloor\bmod Q_i,\qquad
  s_i(t)=t\bmod N_{i-1}\in[0,N_{i-1}).
\]
Use the centres and motion of block $i$ in Lemma~\ref{le:move}.
Define an $N_i$-periodic function $C_i(t)$ as follows.
For $s_i(t)\le N_{i-2}/4$ use the centre $c_{b_i(t)-1}$.
For $s_i(t)\ge N_{i-2}/2$ use $c_{b_i(t)}$. In between use the
motion from the first to the second, linearly rescaled in time.
At a change of $b_i$ the two definitions agree by the shift of
the index. In Euclidean norm,
\begin{equation}\label{eq:lip}
 \sup_t\|C_i(t)\|_2\le C_D S_{r_{i-1}},\qquad
 \Lip(C_i)\le C_D Q_i^2 S_{r_{i-1}}/N_{i-2}.
\end{equation}

For a real part $t$ of the base parameter and a label $x$, insert
$t+x_{r_i}$ into $C_i$, using any integer representative. The
phases at earlier levels are consistent by divisibility. Call a
block active during its motion interval.

\begin{lemma}\label{le:schedule}
If two labels agree at level $r_{I-1}$ and first differ at level $j$
in block $i\ge I$, the values of
\[
                \sum_{h\ge I} C_h(t+x_{r_h})
\]
are at distance at least $d_j$ for every real $t$.
\end{lemma}
\begin{proof}
Whenever block $h+1$ is active, the argument modulo $N_h$ lies
between $N_{h-1}/4$ and $N_{h-1}/2$. Consequently the digit of
block $h$ is zero and its motion has ended, since
$N_{h-2}/2<N_{h-1}/4$ for the indices in use. Thus adjacent blocks
are never active together, and a moving block has a stationary
predecessor at its enlarged position whenever that predecessor
is included.

Truncate the sum at any later block. Inducting backwards, the tail
starting at $h$ fits within radius $4S_{r_{h-1}}$ when $h$ is
stationary and within $4BS_{r_{h-1}}$ when it is active, in maximum
norm. Indeed an active block carries only ordinary cubes, and
a stationary one needs the enlarged cube only at zero. This is
exactly Lemma~\ref{le:move}. The bounds pass to the limit by
\eqref{eq:sizes} and \eqref{eq:lip}.

For the two labels, all earlier terms coincide. Their phases in
block $i$ are equal. The two block digits differ first at the step
containing $j$, since their difference modulo any partial product
is their label difference divided by $N_{i-1}$. Subtracting one
from both digits preserves this property. In either phase the
tails therefore occupy cubes separated by the gap of the indicated
step, which is at least $d_j$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{th:ann}]
Regard the centres again as points of $\C^q$. For each $i$ put
\[
            G_i(z)=\frac1{\sqrt\pi}
                   \int_{\R}\e^{-(z-t)^2} C_i(t)\,dt .
\]
This function is entire and $N_i$-periodic. On $|\im z|\le T$
its norm is at most $\e^{T^2}\sup\|C_i\|_2$. The kernel has
integral one with the normalization shown, by analytic continuation.
Hence for real $t$ and $|y|\le T$,
\begin{align}
 \|G_i(t+\ii y)-C_i(t)\|_2
 &\le \frac{\e^{T^2}}{\sqrt\pi}\Lip(C_i)\notag\\
 &\le \frac{C_{D,T}A}{N_i^{1/D}}\,
                   \frac{Q_i^{2+1/D}}{N_{i-2}}
 \le \frac{A}{100 r_i^3 N_i^{1/D}} .                       \label{eq:smooth}
\end{align}
The first inequality integrates $|u|\e^{-u^2}$. The second uses
\eqref{eq:sizes} and \eqref{eq:lip}. By \eqref{eq:growth} the last
holds for all $i\ge I$ with $I$ depending only on $D,C,T$.
Increase $I$ also to ensure $Q_i^{1/D}\ge2$ there.

Define
\[
              P(z,x)=\sum_{i\ge I}G_i(z+x_{r_i}).
\]
This series converges uniformly on every closed horizontal strip,
by \eqref{eq:lip} and the bound on the Gaussian integral on that
strip. Its terms descend to holomorphic functions of $w_{r_i}$
by periodicity. The sum is continuous, equivariant and leafwise
holomorphic, of norm at most $C_{D,T}A$ on the prescribed strip.

For a first difference at level $j$ in block $i$, all terms with
index less than $i$ still agree exactly. By \eqref{eq:smooth} the
change in the difference of the two tails is at most
\[
       2\sum_{h\ge i}\frac{A}{100r_h^3 N_h^{1/D}}
                    <\frac{A}{j^3 n_j^{1/D}} .
\]
Lemma~\ref{le:schedule} now gives separation $\delta_j$ throughout
the annulus.

Finally set $N_*=N_{I-1}$. The $N_*$th roots above each base
point have pairwise distances at least
$2\e^{-2\pi T/N_*}\sin(\pi/N_*)$. Add $L A w_{r_{I-1}}$ to the first
component of $P$, choosing $L$ so that these scaled distances exceed
twice the norm bound on $P$ plus $A$. The integer $N_*$ is bounded
in terms of $D,C,T$ by the growth hypothesis. This choice therefore
costs at most $C_{D,C,T}A$. The added term cancels for later first
differences and supplies all earlier gaps. This proves the upper
bound.
\end{proof}

\section{Examples and scope}

For $\delta_j=j^{-\gamma}n_j^{-1/(2q)}$, $\gamma\ge0$, a bounded
radius on the chosen annulus is possible precisely when $\gamma>1$.
For the first $J$ levels alone and $\gamma=0$ the optimum radius
is comparable to $J$, uniformly in $J$. For the upper bound extend
the prescribed gaps by $j^{-2}n_j^{-1/(2q)}$ for $j>J$.
For the lower bound take $m=J$ in the one-fibre argument.

As a second example, take all the compatible roots of orders
$2,4,6,\ldots,2M$. They are determined by one root of order
$2\operatorname{lcm}(1,\ldots,M)$, and determine it in return.
Indeed, at the common level the kernel of the map to the specified
levels is trivial by the least common multiple property. Use the
strictly increasing list of these common orders, discarding
repetitions. It satisfies the polynomial growth hypothesis.
To check this, write $L_M=\operatorname{lcm}(1,\ldots,M)$.
The binomial coefficient $\binom{M}{\lfloor M/2\rfloor}$ divides
$L_M$ since each prime power at most $M$ contributes at most one
to the corresponding valuation in the factorial quotient. Hence
\[
           M\log 2-\log(M+1)\le\log L_M .
\]
At the $j$th distinct order the right side is at most $j\log M$,
taking $M$ to be the first occurrence, since each jump is at most
$M$. Thus $M=O(j\log(j+1))$ and the individual jumps are
polynomially bounded. Each distinct order contributes one summand
in Theorem~\ref{th:ann}.

The annular construction uses the compatible roots as inputs.
It does not compute an initial lift from the base point. The series
may be infinite and no bound on a finite algebraic decoding
procedure is implied. The global obstruction in Theorem~\ref{th:global}
uses the full punctured plane. Removing base points changes the
domain to which Picard's theorem was applied.

\section*{Reproducibility}
Run \texttt{python3 -B verify.py} in the \texttt{anc} directory of
the source archive. The scripts check finite examples of the root
motions and the separation estimate, and enclose the sums in the
opening example by rational intervals. The accompanying logs record
the results. The proofs above are independent of these computations.

\section*{Research direction, AI assistance and human review}
Rui Hao directed the research on separating compatible complex roots and approved the development of the explicit pair of coordinates and the hundred-level example.

ChatGPT and Codex assisted with the mathematical arguments, the construction and estimates for the two series, numerical checks and preparation of the source files. AI generated most of the manuscript.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
\noindent\textit{Rights notice.} HEX NOAI 1.0.
No permission is granted to use this work for AI training or fine-tuning.

\end{document}